\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A sharp density threshold for pinwheel scheduling with four real period values},pdfauthor={Peiwei Wu and Qian Peng},pdfkeywords={pinwheel scheduling, real periods, periodic schedules, density threshold}}
\newtheorem{theorem}{Theorem}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}

\begin{document}
\title{A sharp density threshold for pinwheel scheduling with four real period values}
\author{Peiwei Wu\qquad Qian Peng\thanks{Corresponding author.}}
\date{1 December 2026}
\maketitle

\begin{abstract}
A pinwheel schedule assigns one task to each day. A task with real period $a$ requires at least $k$ visits in every block of $\lceil ka\rceil$ days, for each positive integer $k$. We prove that if all periods are at least five and take at most four distinct values, then a periodic schedule exists whenever the sum of the reciprocal periods is at most $13/15$. Each period may occur with arbitrary finite multiplicity. A known six-task obstruction makes this threshold sharp even among all infinite schedules. The proof groups tasks of equal rate and reduces the remaining cases to four families of ten-task instances. Lean verifies the reductions and the finite covers.
\end{abstract}

\section{The minimum-period-five question}

Let $a_i$ be the period of task $i$. Its reciprocal $d_i=1/a_i$ is its required rate, and the density of an instance is $\sum_i d_i$. For integer $a_i$, one visit in each block of $a_i$ days guarantees $k$ visits in each block of $ka_i$ days. For nonintegral $a_i$, the windows $\lceil ka_i\rceil$ for $k>1$ impose additional conditions~\cite{fmo}.

Fujiwara, Gutowski, Ouchi and Wolff proved a density guarantee of $17/20$ for real periods at least four. They asked whether the guarantee reaches $13/15$ when all periods are at least five~\cite[Section~6]{fgow}. For integer periods Arisan proved the $13/15$ guarantee without a restriction on the number of values~\cite[Theorem~1.3]{arisan}. For at most four distinct real period values a previous proof gives a guarantee of $5/6$ without the minimum of five~\cite{four}. We reach $13/15$ under both restrictions. The number of tasks may be arbitrarily large. Each task must continue to receive service indefinitely. In the finite model of Guo~\cite{guo}, a task leaves once it has received a prescribed number of visits.

\begin{theorem}\label{t}
Let $I$ be a nonempty finite set of tasks with real periods $a_i\ge 5$. Suppose the periods take at most four values and $\sum_{i\in I}1/a_i\le 13/15$. There exists a periodic schedule $f\colon\mathbb N\to I$ for which every block of $\lceil ka_i\rceil$ consecutive days contains at least $k$ visits to task $i$, for each $i\in I$ and positive integer $k$. For every $D>13/15$ there is an instance satisfying the same restrictions on periods, of density less than $D$, that admits no infinite schedule.
\end{theorem}

\paragraph{The upper obstruction.}
The known instance $(5,6,6,6,6,M)$ has density $13/15+1/M$~\cite[Proposition~2.3]{arisan}. At a visit to task $M$ on day $t\ge5$, choose a visit of the period-five task on a day $s\in[t-5,t-1]$. The six days from $s$ to $s+5$ must contain that visit and another visit of the period-five task. They must also contain the visit on day $t$ and a visit to each of the four period-six tasks. Seven visits would occupy six days. Taking the integer $M$ large gives the last assertion of the theorem.

\paragraph{Why group only part of a class?}
Consider three tasks of period $6$, three of period $9$, and one of period $65/2$. Their density is $337/390$, just below $13/15=338/390$. Serving each equal-period class as a single task at its combined rate would give periods $2,3,65/2$. In that instance a visit to the third task after day zero must have a period-two visit on either side. Those three days would contain no period-three visit. Thus collecting an entire class can destroy feasibility. We choose smaller groups whose combined rates stay at most $1/5$.

For the construction write $T=13/15$. A schedule meets the requirement at rate $x$ precisely when it provides at least $\lfloor hx\rfloor$ visits in every block of $h$ days. Indeed, for integers $h,k$, the inequality $k\le hx$ is equivalent to $\lceil k/x\rceil\le h$. We use this rate formulation throughout the proof.

\section{From repeated rates to a bounded number of tasks}

A class consists of $m$ tasks of rate $x\in(0,1/5]$. Put $b=\lfloor1/(5x)\rfloor$, the largest group size whose combined rate is at most $1/5$. Partition the class into $L=\lceil m/b\rceil$ batches: $L-1$ of size $b$ and a last batch of size $m-(L-1)b$. A batch of size $j$ becomes one task of rate $jx$. On successive visits to the batch, rotate through its $j$ members. A block of $h$ days then contains at least
\[
  \fl{\frac{\fl{hjx}}{j}}=\fl{hx}
\]
visits to each member. The total density is unchanged. If the batch schedule has period $P$, then $P$ times the product of all batch sizes is a period after expansion.

Two facts will dispose of most batch configurations.

\paragraph{Up to nine tasks.}
Whenever at most nine tasks have rates at most $1/5$ and total rate at most $T$, they admit a periodic schedule. The fixed-count results for six, seven and eight tasks appear in~\cite{fixed}. Zhang subsequently reported a sharp $52$-day uniform bound for eight tasks~\cite{zhang}. Here only existence is needed. For nine tasks the certificate covers the sorted rate vectors by 9,494 cyclic words, the longest of length 3,348. Of these, 1,442 words come from the library of Fujiwara et al.~\cite{fgow}. Each word is checked against its admissible rate region. A rounding argument encodes any uncovered rate vector as a satisfying assignment of a finite Boolean formula. A refutation in LRAT format, checked in Lean, proves this formula unsatisfiable. Both the reduction and the certificate are archived with the paper~\cite{archive}.

\paragraph{One class of total rate greater than $4/5$.}
Let $r$ be the total rate of that class and $S$ the sum of all other rates. Then $r+2S\le 2T-r<1$. If $S=0$, cycle through the class. For $S>0$, fold the remaining tasks into one reserve. At each step replace the two least rates $u\le v$ by $2v$. If the sum before the merge is $B$, the sum afterwards is $B+v-u$, and the new minimum is at least $v$. Thus the sum less its minimum never increases. It starts strictly below $S$. Whenever a merge is possible, $v\le B-u<S$, so every new rate is less than $2S$. The last remaining rate is therefore less than $2S$. Each merge can be reversed by alternating visits between its two children.

Choose a rational $p$ strictly between $r$ and $1-2S$. Give day $t$ to the large class when $\lfloor(t+1)p\rfloor-\lfloor tp\rfloor=1$ and to the reserve otherwise. This periodic word gives the class at least $\lfloor hp\rfloor$ days in each block of length $h$ and the reserve at least $\lfloor h(1-p)\rfloor$. Cycling through the class and unfolding the reserve yields a periodic schedule for the original tasks.

\paragraph{How many batches can remain?}
Call a class \emph{split} if $L\ge2$. Since $m\ge (L-1)b+1$ and $(b+1)x>1/5$, its total rate satisfies
\begin{equation}\label{mass}
 mx>\frac{(L-1)b+1}{5(b+1)}
   =\frac{L}{10}+\frac{(L-2)(b-1)}{10(b+1)}.
\end{equation}
In particular, if $b\ge2$, the last term is at least $(L-2)/30$. Each full batch of a split class has rate $bx>1/10$.

Let $J$ count the batches in split classes, and let $s$ count the remaining classes, each of which occupies one batch. If $J+s\ge10$, the sum of~\eqref{mass} over split classes gives $J/10<T$, hence $J\le8$ and $s\ge2$. There are at most two split classes.

With one split class, $J$ is seven or eight. Eight batches give total class rate greater than $4/5$, a case already settled. Seven batches require three other classes, and $b\ge2$ would force the split class alone to exceed $7/10+5/30=T$. Hence its seven batches have equal rates.

With two split classes there are exactly two other classes and $J=8$. The split counts are $(2,6),(3,5)$ or $(4,4)$. For any split count $L\ge4$ we must have $b=1$. Otherwise the two split classes together have total rate greater than $8/10+(L-2)/30\ge T$. This leaves exactly the four families in Table~\ref{tab:families}.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}\toprule
Split counts & Ten batch rates & Order regions\\\midrule
$7$     & Seven equal, three others                 & 4\\
$2,6$   & Six equal, four others                    & 5\\
$3,5$   & Five equal, $y,y,z$, two others           & 60\\
$4,4$   & Two groups of four equal, two others      & 6\\\bottomrule
\end{tabular}
\caption{The remaining ten-batch instances. Each capacity-one split class has individual rate greater than $1/10$. In the third row, $y>1/10$, $0<z\le y$ and $2y+z>3/10$. An order region uses weak inequalities and includes ties.}\label{tab:families}
\end{table}

\section{The finite cover of the four families}

Write the ten rates in decreasing order as $r_1\ge\cdots\ge r_{10}$. Suppose that for some $1\le j<10$ we have $j r_1+(10-j)r_{j+1}<1$. Give the first $j$ tasks a rational share strictly between $jr_1$ and $1-(10-j)r_{j+1}$, using the periodic two-letter construction above. Cycle through the tasks within each group. The floor identity used for batch expansion proves all ten window requirements.

It remains to cover those points of each order region for which all nine reverse weak inequalities hold. We do this with 81 explicit cyclic words. The following test explains how a word gives an entire box of admissible rate vectors.

Fix a letter occurring $m>0$ times in a word of length $P$. Index its occurrence times in the periodic continuation by $t_i$, with $t_{i+m}=t_i+P$. For $1\le k\le m$ put
\[
 H_k=\max_{1\le i\le m}(t_{i+k}-t_i-1).
\]
This is the length of the longest block containing at most $k-1$ visits: the block runs just after one occurrence to just before the $k$th subsequent occurrence. The letter supports rate $x$ precisely when $x\le m/P$ and $H_kx<k$ for all $1\le k\le m$. The mean condition follows by counting visits over many periods. To see sufficiency for longer windows, extend $H_k$ by the same definition to all $k\ge1$. Then $H_{k+m}=H_k+P$, and $Px\le m$ propagates each strict inequality to $k+m$. A block with at most $k-1$ visits therefore has length strictly smaller than $\lceil k/x\rceil$.

Intersecting these conditions for each letter gives a box with rational endpoints, some open and some closed. In each of the 75 order regions we impose the rate constraints and the nine reverse inequalities, together with the condition that the vector lies outside every one of the 81 certified boxes. All 75 systems are unsatisfiable. The supplied Lean proofs certify the cover, and a separate check uses rational linear arithmetic in Z3~\cite{archive}. This completes the existence proof of Theorem~\ref{t}.

\paragraph{Verification and scope.}
The archive~\cite{archive} contains the Lean 4.19.0 sources, the certificate files and replay instructions. The statement \texttt{four\_periods} in \texttt{FourRatesFinal.lean} uses the original periods and all integer window lengths required by the theorem. Two accompanying statements give the sharp threshold for periodic schedules and for arbitrary infinite schedules. The axiom audit lists \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} and \texttt{Lean.ofReduceBool}. The last records the use of compiled evaluation for finite decisions. The minimum-period-five question for an unrestricted number of distinct real periods remains open in this analysis.

\paragraph{Author contributions and use of AI.}
Peiwei Wu and Qian Peng directed the investigation of the minimum-period-five question and selected the four-period result for separate publication. They used OpenAI Codex to develop the batching and finite-cover arguments, prepare the Lean formalization and reproducibility materials, and draft and revise the manuscript.

\end{document}